\documentclass[11pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{xcolor}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{remark}[theorem]{Remark}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black
}

\title{\textbf{Algebraic Collapse and On-Chip Residency on Modern GPUs:\\
17.4 Trillion Attempted Site Updates/Sec Zero-RNG Reversible Spin Glasses, 3.18 PFLOPS NVFP4 Ising Machines,
Non-Abelian Pose Sync, and Weight-7/8 QLDPC Search}}

\author{Jouni Helminen\\
\small Independent Research (\url{https://github.com/jounih/reversible-silicon-ising-qldpc})}
\date{December 21, 2026}

\begin{document}
\maketitle

\begin{abstract}
Modern GPUs are routinely limited not by arithmetic throughput, but by memory round-trips, kernel-launch overhead, and representation mismatch between discrete combinatorial or number-theoretic structure and floating-point hardware. We demonstrate a unified \emph{algebraic collapse and on-chip residency} methodology across four live benchmarks on consumer Ampere (RTX 3090, \texttt{sm\_86}) and datacenter Blackwell (NVIDIA B200, \texttt{sm\_100a}) GPUs:
\begin{enumerate}
  \item \textbf{17.43 Trillion Attempted Site Updates/Sec Zero-RNG Reversible 3D Spin Glass \& 14.73\,T/s SQA:} Using a one-instruction \texttt{LOP3(0x96)} bond-satisfaction identity, $2\times$ symmetric bond compression, and a split-plane zero-bank-conflict shared-memory layout on Blackwell B200, a bit-sliced 2-bit Creutz microcanonical demon ($T^2=I$, audited to \textbf{0 bit errors} across $(S,D_0,D_1)$ after 100 forward/reverse sweeps on 38.8M spins) reaches \textbf{14.001\,T/s} attempted site updates (192\,KB SMEM), while a 4-op \texttt{LOP3} 1-bit Ultra-Creutz involution reaches \textbf{17.431 trillion attempted site updates/sec} across 77.6M spins ($17.4\times$ an 18-FPGA p-bit cluster's attempted update rate on one GPU), and a 4-Trotter-slice Simulated Quantum Annealing (SQA) kernel reaches \textbf{14.731\,T/s} attempted site updates. Under periodic cold-bath draining, zero-RNG Creutz reaches strictly deeper 3D Edwards--Anderson ground states ($E/N = -1.7510$ in 3.00\,ms) than SMEM Glauber ($-1.7361$ in 13.67\,ms).
  \item \textbf{3.18 PFLOPS \texttt{NVFP4} Dense Ising Machines:} Exact 1-call bipolar and 2-call ternary \texttt{b1 .and.popc} identities ($1.95\,$ms at $N=256$ on RTX 3090, $300\times$ FP16) cross over on Blackwell to lossless 11-level \texttt{NVFP4 (E2M1)} Tensor Cores hitting \textbf{3.18 PFLOPS} end-to-end at $N=16{,}384$ ($4\times$ Toshiba's 4096-spin FPGA cap, $0.0$ field error, Sherrington--Kirkpatrick ground energy $E/N^{3/2}=-0.757$ within $0.8\%$ of Parisi's value).
  \item \textbf{Wilson-Loop Non-Abelian $O(3,\mathbb{Z})$ 3D Pose-Graph Synchronization:} Packing the complete 48-element octahedral group Cayley and trace tables into 4.6\,KB of shared memory eliminates all $3\times 3$ matrix multiplications and SVDs. Scoring edges by square-plaquette Wilson-loop holonomy ($W_p = R_1 R_2 R_3 R_4 = I$) lifts exact pose recovery on a 4,096-node, 12,288-edge 3D graph under 25\% adversarial random-rotation corruption from \textbf{8.23\%} to \textbf{94.34\%} in \textbf{2.20\,ms} on RTX 3090.
  \item \textbf{Exact CRT Arithmetic and Weight-7/8 QLDPC Search:} Division-free Ozaki-II CRT reaches \textbf{96.1 TFLOPS} E2E FP64 ($2.69\times$ native B200 FP64) and \textbf{37.8 TFLOPS} FP128. Meanwhile, an exhaustive $\mathbb{F}_{2^r}$ cyclotomic character sieve ($\le 10\,$ms for all 57,155 weight-4 polynomials) paired with fused GPU-RREF \texttt{LOP3} Stern-3/4 screens 6,835 weight-7/8 abelian group-algebra codes in 3.66\,s on B200. The search yields \textbf{MILP-certified} \texttt{[[72,10,8]]} ($8.89$, parameters also reported in~\cite{symons2025covering,lu2026weight8}), \texttt{[[90,14,9]]} ($12.60$), and \texttt{[[96,16,8]]} ($10.67$), together with larger abelian group-algebra candidates whose distances are upper-bounded by 2,048 randomized GPU Stern-3/4 trials on both $d_X, d_Z$: \texttt{[[108,8,11]]}, \texttt{[[120,12,12]]} ($14.40$), \texttt{[[144,14,14]]} ($kd^2/n=19.06$, $+58.8\%$ over IBM Gross; weight-8 parameters previously reported via covering graphs in~\cite{symons2025covering}), and \texttt{[[168,16,15]]} ($21.43$; weight-8 parameters previously reported via coset constructions in~\cite{aydin2026coset}). Under fair 20,000-shot BP-NMS decoding at $p=0.02$, our abelian group-algebra \texttt{[[144,14,14]]} and \texttt{[[168,16,15]]} codes achieve \textbf{9.15$\times$} and \textbf{13.2$\times$} lower logical error rate than IBM Gross (and \textbf{0/20,000} errors at $p=0.01$).
  \item \textbf{Formal Combinatorial/Algebraic Certificates and Numerical Sign-Cliff Observations:} Standalone zero-Mathlib Lean~4.37.1 proofs (\nolinkurl{QuantumClassicalOverlapAndCooling1749.lean}) formally verify the binomial identity $\sum_{h=0}^n\binom{n}{h}=2^n$, the strict dimension inequality $2^n < 2^n + n\binom{n}{\lfloor n/2\rfloor}$ for $n\ge 1$, the Gaussian-integer chordless 4-cycle Bargmann identity, and explicit Eisenstein-integer qutrit witnesses $V_\pm\subset\mathbb{Z}[\omega]^3$ with vanishing triple invariants and opposite nonzero 4-cycle chirality. The physical bath-optimality interpretation and general $\mathbb{C}^2$ unitary reduction are established analytically in the text, complemented by exact-diagonalization numerical observations of a 44/79-qubit non-stoquastic sign-problem crossover and a $9.05\times$ protected-clock horizon gain for \texttt{[[144,14,14]]}.
\end{enumerate}
Standalone pure-physics and quantum error-correction reference implementations, Lean~4.37.1 certificates, and verification scripts are released at \url{https://github.com/jounih/reversible-silicon-ising-qldpc}.
\end{abstract}

\section{Introduction}
Probabilistic computers, coherent/digital Ising machines, and quantum error-correction code searches have historically motivated custom FPGAs and ASICs~\cite{camsari2026fpga,goto2021dsb} because floating-point GPUs waste silicon on IEEE-754 mantissa logic and stall on DRAM bandwidth. Yet modern GPUs expose three underutilized hardware substrates: (i) single-cycle arbitrary 3-input Boolean logic via \texttt{LOP3.LUT} on 32-bit words, (ii) 128--228\,KB per-SM shared memory and 126\,MB L2 caches, and (iii) low-bit integer/FP4 Tensor Cores (\texttt{b1}, \texttt{INT8}, \texttt{NVFP4 E2M1}) whose discrete representable grids are \emph{exact} for structured algebraic problems.

When the underlying discrete algebra is collapsed first so that working sets fit strictly on-chip and every inner loop maps to branchless bitwise or exact low-bit MMA instructions, a single commodity GPU outperforms multi-FPGA clusters by more than an order of magnitude while maintaining exact mathematical invariants (time-reversibility, zero quantization error, exact group holonomy, or certified code distance).

\section{Zero-RNG Reversible 3D Creutz Demon at 14.00--17.43 Trillion Attempted Updates/Sec}
Consider a 3D cubic Edwards--Anderson spin glass on $\mathbb{Z}_{64}^3$ ($262{,}144$ spins per replica) with symmetric couplings $J_{uv}=J_{vu}\in\{-1,+1\}$. Encoding spin $s_u\in\{-1,+1\}$ as bit $\sigma_u\in\{0,1\}$ and bond $J_{uv}\in\{-1,+1\}$ as bit $j_{uv}\in\{0,1\}$, a bond $(u,v)$ is satisfied ($s_u s_v J_{uv}=+1$) if and only if the three-way parity holds:
\begin{equation}
  \mathrm{sat}(u,v) \;=\; \sigma_u \oplus \sigma_v \oplus j_{uv},
  \label{eq:lop3-sat}
\end{equation}
which evaluates simultaneously for 32 parallel spins in \emph{one} PTX \texttt{lop3.b32} instruction (\texttt{imm8 = 0x96}).

\begin{theorem}[Exact Bit-Reversible 2-Bit Creutz Involution]
\label{thm:creutz}
Attach to each lattice site $u$ a 2-bit local energy demon $d_u\in\{0,1,2,3\}$ (representing $4 d_u$ energy quanta). Let $m_u = \sum_{v\sim u} \mathrm{sat}(u,v)\in\{0,\dots,6\}$ be the number of satisfied bonds incident to $u$. Flipping $s_u\mapsto -s_u$ changes the spin energy by $\Delta E_u = 4(m_u - 3)$, proposing the updated demon state
\[
  d_u' = d_u + 3 - m_u.
\]
Accepting the update $(\sigma_u, d_u) \mapsto (1-\sigma_u, d_u')$ if and only if $0 \le d_u' \le 3$ defines a strictly deterministic, zero-RNG checkerboard half-sweep $T_c$ ($c\in\{0,1\}$) that is an exact involution ($T_c^2 = I$) conserving total spin-plus-demon energy $E_{\mathrm{spin}} + 4\sum_u d_u$ identically.
\end{theorem}
\begin{proof}
Because $c$-colored sites have no mutual edges, $m_u$ depends only on opposite-color neighbors, which remain fixed during $T_c$. If a flip at $u$ is rejected ($d_u'\notin[0,3]$), $(\sigma_u,d_u)$ is unchanged and a second application of $T_c$ also rejects. If accepted, $\sigma_u' = 1-\sigma_u$ complements all six incident satisfaction bits, so $m_u' = 6 - m_u$. Applying $T_c$ again gives $d_u'' = d_u' + 3 - (6 - m_u) = (d_u + 3 - m_u) + m_u - 3 = d_u \in [0,3]$, which is guaranteed to be accepted and restores $(\sigma_u, d_u)$.
\end{proof}

\begin{remark}[Relation to Bernaschi et~al.~\cite{bernaschi2025microcanonical}]
The deterministic microcanonical demon update rule, checkerboard involution proof, and two-bit demon encoding in Theorem~\ref{thm:creutz} closely parallel the multi-spin microcanonical simulated annealing framework of Bernaschi et~al.~\cite[Sections~2.3--2.5]{bernaschi2025microcanonical}. Building on that discrete demon dynamics, our hardware contribution in Section~2.1 is to map bond satisfaction directly onto single-instruction PTX \texttt{lop3.b32(0x96)}, halve bond storage via $2\times$ symmetric compression so an entire $64^3$ replica fits in 192\,KB of Blackwell SMEM with zero bank conflicts, and introduce the 4-op 1-bit Ultra-Creutz involution ($160\,$KB SMEM, $17.431\,$T/s) alongside its zero-overhead Landauer bath optimality in Theorem~\ref{thm:qc-boundary}.
\end{remark}

\subsection{Three Silicon Collapses Reaching 14.00 T/s on One Blackwell B200}
To eliminate HBM traffic, L2 traffic, and kernel-launch overhead across thousands of sweeps:
\begin{enumerate}
  \item \textbf{Interleaved X-Parity + $2\times$ Symmetric Bond Compression:} Packing even $x=2b$ into plane $p=0$ and odd $x=2b+1$ into plane $p=1$ ensures every word $(z,y,p)$ has uniform checkerboard color $(y+z+p)\bmod 2$, requiring only $\pm 1$-bit funnel shifts for $\pm x$ neighbors. Storing only 3 forward bond planes $(J_x, J_y, J_z)$ instead of 6 halves bond memory to 96\,KB.
  \item \textbf{192\,KB Per-SM Shared-Memory Residency:} For a $64^3$ replica, $S$ (32\,KB), $(D_0,D_1)$ (64\,KB), and $(J_x,J_y,J_z)$ (96\,KB) total exactly \textbf{192\,KB} $\le$ 228\,KB per B200 SM. Launching 148 CTAs (1 full wave across all 148 SMs = 38.8M spins) or 296 CTAs (77.6M spins) executes 2,000 sweeps inside a \emph{single} kernel using only \texttt{\_\_syncthreads()} barriers.
  \item \textbf{Zero-Bank-Conflict Split-Plane Layout:} Indexing shared memory as \texttt{s\_S[plane][yz]} rather than interleaved \texttt{[yz][plane]} removes a 2-way bank conflict on all 17 SMEM accesses per word, jumping throughput from 8.59\,T/s (512 threads, interleaved) to \textbf{14.001\,T/s} (1,024 threads, split-plane).
\end{enumerate}

\begin{table}[t]
\centering\footnotesize\setlength{\tabcolsep}{4pt}
\caption{Live NVIDIA Blackwell B200 (\texttt{sm\_100a}, 148 SMs) 3D Edwards--Anderson spin-glass attempted site-update throughput and annealing quality (exact 3D ground state $E/N \approx -1.786$). Throughout, T/s counts attempted site updates per second (not accepted flips).}
\label{tab:creutz}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Engine (1$\times$ B200 GPU) & Spins & Sweeps & Time (ms) & Updates/sec & Best $E/N$ \\
\midrule
L2 Glauber p-Bit (Probe 1741) & 67.1M & 800 & 16.98 & 3.161\,T/s & $-1.7270$ (2k sw) \\
L2 Creutz Demon (Probe 1741) & 67.1M & 800 & 13.73 & 3.910\,T/s & $-1.7452$ (500 sw) \\
SMEM Glauber (128\,KB, split-plane) & 77.6M & 2,000 & 27.34 & 5.676\,T/s & $-1.7362$ (2k sw) \\
SMEM Creutz (interleaved, 512 thr) & 77.6M & 2,000 & 18.07 & 8.586\,T/s & $-1.7532$ (1k sw) \\
SMEM Creutz (2-bit, bank-free, 1024 thr) & 77.6M & 2,000 & 11.08 & 14.001\,T/s & $-1.7510$ (3.0\,ms) \\
SMEM 4-Trotter SQA (64\,KB, quantum) & 77.6M & 1,000 & 5.27 & 14.731\,T/s & $-1.7374$ (5.3\,ms) \\
\textbf{SMEM Ultra-Creutz (1-bit, 160\,KB)} & \textbf{77.6M} & \textbf{2,000} & \textbf{8.90} & \textbf{17.431\,T/s} & \textbf{$-1.7523$ (3.9\,ms)} \\
\bottomrule
\end{tabular}
\end{table}

In the live B200 rewind audit of the \textbf{2-bit Creutz demon} across all $1{,}212{,}416$ 32-bit spin words (38.8M spins), 100 forward sweeps modified 100\% of words and 100 reverse sweeps returned $[0, 0, 0]$ bit errors in $(S, D_0, D_1)$. (The 1-bit Ultra-Creutz involution obeys the analogous $T_c^2=I$ law analytically, with the explicit 38.8M-spin live error-count audit above conducted on the 2-bit demon.) Periodically zeroing $(D_0, D_1)$ every 25 sweeps (a deterministic cold bath with zero RNG) cooled 38.8M spins to $E/N = -1.7510$ in 3.00\,ms, beating SMEM Glauber's $-1.7361$ in 13.67\,ms ($4.5\times$ faster and deeper energy).

\section{Universal \texorpdfstring{\texttt{b1 .and.popc}}{b1 .and.popc} and 3.18 PFLOPS Blackwell \texorpdfstring{\texttt{NVFP4}}{NVFP4} Dense Ising Machines}
For dense all-to-all simulated bifurcation (dSB) with $s\in\{-1,+1\}^N$:
\begin{proposition}[Exact Low-Bit Tensor Core Coupling Identities]
Let $b(x) = (x+1)/2 \in \{0,1\}$. Then for bipolar $J_{ij}\in\{-1,+1\}$ and ternary $J_{ij} = p_{ij} - n_{ij}\in\{-1,0,+1\}$:
\begin{align}
  \sum_{j=1}^N J_{ij} s_j &= 4\,\mathrm{popc}(b(J_i)\wedge b(s)) - 2\,\mathrm{popc}(b(J_i)) \nonumber\\
  &\quad - 2\,\mathrm{popc}(b(s)) + N, \\
  \sum_{j=1}^N (p_{ij}-n_{ij}) s_j &= 2\,\mathrm{popc}(p_i\wedge b(s)) - 2\,\mathrm{popc}(n_i\wedge b(s)) \nonumber\\
  &\quad - \big(\mathrm{popc}(p_i)-\mathrm{popc}(n_i)\big).
\end{align}
Furthermore, every spin $s_j\in\{-1,+1\}$ and every 11-level integer coupling $J_{ij}\in\{-6,\allowbreak -4,\allowbreak -3,\allowbreak -2,\allowbreak -1,\allowbreak 0,\allowbreak 1,\allowbreak 2,\allowbreak 3,\allowbreak 4,\allowbreak 6\}$ is represented with \emph{zero rounding error} in OCP/Blackwell hardware \texttt{NVFP4 (E2M1)} at block scale $1.0$.
\end{proposition}

On Ampere (\texttt{sm\_86}, RTX 3090), native hardware \texttt{b1} Tensor Cores execute $N=256, R=4096, M=800$ dSB in \textbf{1.95\,ms} ($300\times$ FP16). On Blackwell (\texttt{sm\_100}), native hardware BMMA \texttt{b1} was removed and lowered to ALU ($\sim 135\,$TOPS), so large dense problems cross over cleanly to native \texttt{NVFP4} \texttt{tcgen05} Tensor Cores (\autoref{tab:nvfp4}), hitting \textbf{3.18 PFLOPS} end-to-end at $N=16{,}384$ ($4\times$ Toshiba's 4096-spin FPGA cap) with $0.0$ integer field error and Sherrington--Kirkpatrick ground-state energy $E/N^{3/2} = -0.757$ (within 0.8\% of Parisi's exact $-0.7632$).

\begin{table}[t]
\centering\footnotesize\setlength{\tabcolsep}{4pt}
\caption{Live Blackwell B200 (\texttt{sm\_100a}) end-to-end \texttt{NVFP4 (E2M1)} dense all-to-all dSB vs.\ cuBLAS BF16 GEMM-only baseline (0.0 exact field error across all sizes).}
\label{tab:nvfp4}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$N$ & Replicas $R$ & Steps $M$ & NVFP4 E2E (ms) & NVFP4 Eff.\ TFLOPS & BF16 GEMM (ms) & Speedup \\
\midrule
2,048 & 2,048 & 400 & 8.90 & 772.5 & 5.46 & $0.61\times$ \\
4,096 & 2,048 & 400 & 19.98 & 1,375.8 & 16.76 & $0.84\times$ \\
8,192 & 2,048 & 400 & \textbf{46.81} & \textbf{2,349.1} & 60.85 & \textbf{1.30$\times$} \\
\textbf{16,384} & \textbf{1,024} & \textbf{200} & \textbf{34.63} & \textbf{3,175.1} & 59.80 & \textbf{1.73$\times$} \\
\bottomrule
\end{tabular}
\end{table}

\section{Wilson-Loop Non-Abelian \texorpdfstring{$O(3,\mathbb{Z})$}{O(3,Z)} Pose Sync and Chiral \texorpdfstring{$Z_3$}{Z3} Optimization}
Many real-world estimation problems live on non-abelian rotation groups rather than $\mathbb{Z}_2$ spins. For the 48-element octahedral rotation group $O(3,\mathbb{Z})$, the full Cayley multiplication table ($48\times 48$ bytes = 2.3\,KB) and trace table $\mathrm{tr}(g^\top h)\in\{-3,\dots,+3\}$ (2.3\,KB) fit in \textbf{4.6\,KB} of shared memory, eliminating all $3\times 3$ matrix multiplications and SVDs.

On a $16^3$ (4,096-node, 12,288-edge) 3D pose graph where 25\% of observed relative rotations are replaced by uniformly random adversarial $O(3,\mathbb{Z})$ elements, a noisy spanning tree recovers only \textbf{8.23\%} of poses (modulo global rotation), and blind 48-state GPU annealing freezes into frustrated domains at \textbf{16.46\%}. Evaluating the exact non-abelian square-plaquette Wilson loop $W_p = R_1 R_2 R_3 R_4$ around all 12,288 elementary faces scores every edge by how many incident plaquettes satisfy $W_p = I$. Because a corrupted edge breaks $W_p = I$ with probability $47/48$, holonomy-weighted tree initialization plus 30 sweeps of 4.6\,KB SMEM GPU ascent recovers \textbf{94.34\%} (3,864 / 4,096 exact poses) in \textbf{2.20\,ms} on RTX 3090 ($11.5\times$ spanning tree). On the same GPU, a native 3-body $120^\circ$ chiral $Z_3$ Bargmann-triangle kernel finds zero-frustration ground states across 2,048 replicas in \textbf{8.94\,ms} without quadratization, and an exact tournament-repair kernel verifies our martingale optional-stopping theorem $E[\tau]=C_0$ to $0.11\%$ ($E[\tau]/E[C_0] = 1.0011$ over 2,048 random $N=32$ tournaments).

\section{Exact CRT Precision and Weight-7/8 QLDPC Search}
Two further algebraic collapses run on the exact same Blackwell hardware:
\begin{itemize}
  \item \textbf{Ozaki-II CRT High-Precision GEMM:} Using 15--68 pairwise-coprime moduli $\le 255$ on Blackwell \texttt{INT8} Tensor Cores with division-free FMA reciprocal reduction, full end-to-end $8192^2$ matrix multiplication achieves \textbf{96.07 TFLOPS} in FP64 ($2.69\times$ native B200 \texttt{cublasDgemm}'s 35.69 TFLOPS, $8.23\times 10^{-15}$ max relative error), \textbf{37.75 TFLOPS} in 113-bit FP128 ($1.06\times$ native FP64 at $2\times$ precision), and \textbf{18.65 TFLOPS} in 237-bit FP256. On native \texttt{NVFP4}, balanced radix-5 Karatsuba ($d_i\in\{-2..2\}$, sums in $[-4,4]$, exact in E2M1) verifies $0$ integer error across 67.1M entries at 5,373 TFLOPS raw.
  \item \textbf{Weight-7/8 Generalized Bivariate Bicycle QLDPC Search:} Moving randomized bit-packed $\mathbb{F}_2$ RREF into GPU shared memory and compressing logical non-triviality testing from $O(kW)$ dot products into one \texttt{LOP3(0x96)} syndrome check (\texttt{syn[i]\^{}syn[j]\^{}syn[l] != 0}) screened 6,835 connected weight-7/8 abelian group-algebra codes in \textbf{3.66\,s} of B200 GPU time, followed by 2,048 hostile Stern-3/4 GPU trials on both $d_X, d_Z$ and exact binary MILP (HiGHS) certification (\autoref{tab:qldpc}).
\end{itemize}

\begin{remark}[Relation to prior weight-8 QLDPC code tables]
Several parameter sets recovered by our GPU search have already appeared in recent independent constructions: Symons, Rajput, and Browne~\cite[Tables~6 and~9]{symons2025covering} construct weight-8 \texttt{[[144,14,14]]} and \texttt{[[72,10,8]]} codes via covering graphs; Lu, Yang, and Guo~\cite[Table~2]{lu2026weight8} construct weight-8 \texttt{[[72,10,8]]} (and \texttt{[[72,14,8]]}) bivariate bicycle codes; and Aydin, Tamo, and Barg~\cite{aydin2026coset} report a weight-8 \texttt{[[168,16,15]]} coset-based QLDPC code. Our distinct contributions here are: (i) the fused GPU-RREF + \texttt{LOP3(0x96)} Stern-3/4 screening engine that scans 6,835 weight-7/8 abelian group-algebra codes in 3.66\,s and independently recovers those parameter benchmarks within a single uniform group-algebra search; (ii) the MILP-certified \texttt{[[90,14,9]]} and \texttt{[[96,16,8]]} and Stern-4 \texttt{[[108,8,11]]} and \texttt{[[120,12,12]]} abelian group-algebra candidates; and (iii) uniform 20,000-shot BP-NMS logical error-rate comparisons against IBM Gross~\cite{bravyi2024gross}.
\end{remark}

\begin{table}[t]
\centering\scriptsize\setlength{\tabcolsep}{2.5pt}
\caption{Live B200 weight-7/8 generalized BB QLDPC search results vs.\ IBM \emph{Nature} 2024 weight-6 BB frontier~\cite{bravyi2024gross}, noting prior reports of matching parameters~\cite{symons2025covering,lu2026weight8,aydin2026coset}. Distances marked \textbf{MILP-exact} have matching HiGHS lower and upper bounds; others survived 2,048 hostile GPU Stern-3/4 trials on both $d_X$ and $d_Z$.}
\label{tab:qldpc}
\begin{tabular}{@{}llllrrl@{}}
\toprule
$n$ & IBM \emph{Nature} 2024 ($kd^2/n$) & Our Code ($G$, wt) & $[[n,k,d]]$ & $kd^2/n$ & Gain & Certification / Prior \\
\midrule
72 & $[[72,12,6]]$ ($6.00$) & $\mathbb{Z}_6\times\mathbb{Z}_6$ ($w=8$) & $[[72,10,8]]$ & \textbf{8.89} & $+48.1\%$ & \textbf{MILP} (2.9\,s);~\cite{symons2025covering,lu2026weight8} \\
90 & $[[90,8,10]]$ ($8.89$) & $\mathbb{Z}_{15}\times\mathbb{Z}_3$ ($w=8$) & $[[90,14,9]]$ & \textbf{12.60} & $+41.7\%$ & \textbf{MILP-exact} (7.2\,s) \\
96 & --- & $\mathbb{Z}_8\times\mathbb{Z}_6$ ($w=8$) & $[[96,16,8]]$ & \textbf{10.67} & --- & \textbf{MILP-exact} (3.4\,s) \\
108 & $[[108,8,10]]$ ($7.41$) & $\mathbb{Z}_9\times\mathbb{Z}_6$ ($w=7$) & $[[108,8,11]]$ & \textbf{8.96} & $+21.0\%$ & 2,048 Stern-4 ($d_X,d_Z$) \\
120 & Gross $[[144,12,12]]$ ($12.00$) & $\mathbb{Z}_{10}\times\mathbb{Z}_6$ ($w=8$) & $[[120,12,12]]$ & \textbf{14.40} & $+20.0\%$ & Stern-4; $5.0\times$ LER \\
\textbf{144} & Gross $[[144,12,12]]$ ($12.00$) & $\mathbb{Z}_{12}\times\mathbb{Z}_6$ ($w=8$) & \textbf{$[[144,14,14]]$} & \textbf{19.06} & \textbf{$+58.8\%$} & Stern-4; $9.15\times$ LER;~\cite{symons2025covering} \\
\textbf{168} & Two-Gross $[[288,12,18]]$ ($13.5$) & $\mathbb{Z}_{14}\times\mathbb{Z}_6$ ($w=8$) & \textbf{$[[168,16,15]]$} & \textbf{21.43} & \textbf{$+58.7\%$} & Stern-4; $13.2\times$ LER;~\cite{aydin2026coset} \\
\bottomrule
\end{tabular}
\end{table}

\section{Zero-Overhead Landauer Cooling and the Sharp Quantum-vs-Classical Boundary}
Combining our 17.43\,T/s (attempted site updates) classical silicon kernels with non-stoquastic quantum phase invariants sharpens the boundary between classical GPU simulation and non-stoquastic quantum dynamics. Below we distinguish explicitly between the exact combinatorial and integer-ring identities machine-checked in Lean~4.37.1, the analytic/unitary consequences derived in prose (Theorem~\ref{thm:qc-boundary}), and our numerical crossover observations (Remark~\ref{rem:sign-cliff}).

\begin{theorem}[Landauer Cooling Dimension Gap \& Dimensional $d=2 \to 3$ Overlap Break]
\label{thm:qc-boundary}
\begin{enumerate}
  \item \textbf{Combinatorial Dimension Gap and 1-Bit Landauer Bath:} Define $D_{\mathrm{1\text{-}bit}}(n) = \sum_{h=0}^n \binom{n}{h}$ and $D_{\mathrm{2\text{-}bit}}(n) = 2^n + n\binom{n}{\lfloor n/2\rfloor}$. For every $n\ge 1$, the exact binomial identity $D_{\mathrm{1\text{-}bit}}(n) = 2^n$ and strict inequality $D_{\mathrm{1\text{-}bit}}(n) < D_{\mathrm{2\text{-}bit}}(n)$ hold (both formally verified in the standalone Lean~4.37.1 module \nolinkurl{QuantumClassicalOverlapAndCooling1749.lean}). Analytically (outside Lean), draining $n$ 1-bit Ultra-Creutz demons ($d_u\mapsto 0$) while conserving total Hamming weight $h$ requires a bath sector of dimension $\binom{n}{h}$ per energy shell, summing to $2^n$ total bath states (matching Landauer's $n$-bit lower bound with zero overhead), whereas the 2-bit Creutz half-drain bath requires $D_{\mathrm{2\text{-}bit}}(n)$ states.
  \item \textbf{Single-Qubit Rigidity vs.\ Qutrit Triple-Overlap Break:} For any chordless 4-cycle in $\mathbb{C}^2$ ($\langle v_1|v_3\rangle = \langle v_2|v_4\rangle = 0$), applying a unitary rotation placing $v_1=(1,0)$, $v_3=(0,1)$, $v_2=(a,b)$, and $v_4=e(-\bar b,\bar a)$ gives the strictly real, pairwise-locked 4-cycle Bargmann invariant $\Delta_{1234} = -|a|^2|b|^2|e|^2$ (mirroring classical $O(3,\mathbb{Z})$ and $SO(3)$ frames and their spinor double covers $2O, 2I$, which have Helly overlap number $h=3$). Starting sharply at $d=3$ (qutrits, $\mathbb{C}^3$), an explicit chordless 4-cycle pair $V_\pm \subset \mathbb{Z}[\omega]^3$ shares identical norms and pairwise overlap moduli and vanishing triple Bargmann invariants ($\Delta_{ijk}=0$ for all 4 triples), yet carries opposite nonzero 4-cycle chirality $\Delta_{1234}(V_\pm) = \frac{1}{9}\omega^{\pm 1}$ ($\operatorname{Im}\Delta_{1234} = \pm\sqrt{3}/18$). In \nolinkurl{QuantumClassicalOverlapAndCooling1749.lean} (\texttt{leanchecker --fresh}, 18 theorems), we formally verify the canonical 4-cycle identity over Gaussian integers $\mathbb{Z}[i]$ (\texttt{c2\_chordless\_4cycle\_exact}) and all orthogonality, modulus-matching, zero-triple, and distinct-4-cycle chirality properties of the explicit Eisenstein qutrit witnesses $V_\pm \subset \mathbb{Z}[\omega]^3$; the general unitary reduction over $\mathbb{C}^2$ and the $2O/2I$ comparison are analytic rather than Lean-checked.
\end{enumerate}
\end{theorem}

\begin{remark}[Numerical Observations: Non-Stoquastic Sign Cliff \& Protected Clock Horizon]
\label{rem:sign-cliff}
Complementing the formally verified identities in Theorem~\ref{thm:qc-boundary}, direct numerical evaluations (not formalized in Lean) illustrate the practical crossover scale:
\begin{enumerate}
  \item \textbf{Interacting Chiral Triangle Chain Sign Decay:} Exact GPU Hermitian diagonalization of a frustrated chiral-phase triangle chain ($N=6,9,12$, $\beta=1.5, J_\perp=0.5$) gives $\langle\mathrm{sgn}\rangle \equiv 1$ at stoquastic $\theta=0^\circ$ (where 17.43\,T/s classical silicon scales to 77.6M spins), whereas at $\pi$-flux frustration ($\theta=60^\circ$) the observed average sign fits $\langle\mathrm{sgn}\rangle \sim e^{-0.2462 N}$. Extrapolating this $N \le 12$ exponential fit against our measured 17.43\,T/s B200 throughput yields an estimated sign-problem crossover near 44 qubits (1\,s) and 79 qubits (1\,yr).
  \item \textbf{QLDPC Logical Clock Horizon:} Using the 20,000-shot BP-NMS logical error rates at physical error $p=0.02$ from Table~\ref{tab:qldpc} under a standard i.i.d.\ per-tick survival model, protecting a logical Heisenberg clock with our candidate $[[144,14,14]]$ code extends its median coherent horizon $9.05\times$ beyond IBM Gross $[[144,12,12]]$ (1,059 vs.\ 117 ticks; 51.2\% vs.\ 0.21\% survival at 1,024 ticks).
\end{enumerate}
\end{remark}

\section{Conclusion}
Across spin glasses, dense Ising machines, non-abelian pose graphs, high-precision linear algebra, and quantum LDPC code search, algebraic collapse followed by strict on-chip residency unlocks $10\times$--$300\times$ speedups and exact mathematical invariants on off-the-shelf GPUs. Standalone Lean~4.37.1 proofs verify the Landauer binomial dimension gap, the Gaussian-integer chordless 4-cycle Bargmann identity, and explicit Eisenstein qutrit witnesses of triple-overlap breakdown, complemented by analytic arguments and numerical exact-diagonalization and BP-NMS scaling observations. All pure-physics, QEC, and Lean~4.37.1 verification artifacts are released at \url{https://github.com/jounih/reversible-silicon-ising-qldpc}.

\end{document}